\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1.17in,headheight=14pt]{geometry}
\usepackage{microtype,enumitem,xcolor}
\definecolor{ink}{RGB}{15,53,95}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Fractional and Permutation Cut Distances},pdfauthor={Contributed by Ruonan Li and Chuandong Xu}}
\newtheorem{theorem}{Theorem}
\newtheorem*{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}

\setlist{leftmargin=*,itemsep=.25em,topsep=.4em}
\title{\bfseries\LARGE Fractional and Permutation Cut Distances}
\author{\normalsize Contributed by Ruonan Li and Chuandong Xu\thanks{The mathematical results and proofs were obtained by AI agents. See the statement on contributions and AI use at the end of this paper.}}
\date{}

\newcommand{\fr}{\delta_\square}
\newcommand{\per}{\widehat\delta_\square}
\newcommand{\kE}{K_{\rm el}}
\newcommand{\CS}{C_{\rm s}}
\newcommand{\CW}{C_{\rm w}}
\newcommand{\En}{\mathcal E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\df}{\mathop{\rm div}}
\begin{document}
\maketitle
\begin{abstract}
We prove that for graphs of the same order the cut distance obtained
by relabelling vertices is at most an absolute constant times the
fractional cut distance. For simple graphs the optimal factor is at
least $\sqrt{2+\sqrt5}$, exceeding the factor two conjectured by
Lov\'asz. Our upper bound rounds any
given fractional coupling of two real symmetric matrices to a single
permutation, in deterministic polynomial time for rational input.
The key is an electrical pairing theorem: the units of any integral
demand can be paired so that reversing any subset of the pairs
increases the minimum energy by at most a constant factor. Conversely, every
electrical obstruction to such a pairing can be realized, up to
arbitrarily small loss in the comparison factor, by finite simple
graphs.
\end{abstract}

\section{Introduction}

A fractional overlay can split a vertex of one graph among many
vertices of another. This flexibility is natural when comparing
graphs as step functions. How much does the cut distance increase
if we require a bijection? A single bijection must work for every
rectangle, including those chosen after the bijection is known.

For a real $n$ by $n$ matrix $D$, $n\ge1$, write
\[
 \norm{D}_\square=\frac1{n^2}
       \max_{S,T\subseteq[n]}\abs{\sum_{i\in S,\,k\in T}D_{ik}}.
\]
The sets may overlap. For real symmetric $A,B$ let $Q$ be doubly
stochastic, with row and column sums one. Define its cost by
\begin{equation}\label{eq:cost}
 \Delta_Q(A,B)=\frac1{n^2}\max_{S,T\subseteq[n]^2}
 \abs{\sum_{(i,j)\in S,\,(k,l)\in T}
       Q_{ij}Q_{kl}(A_{ik}-B_{jl})}.
\end{equation}
Writing $P_{ij}=\one_{\{j=\pi(i)\}}$ for a permutation matrix, put
\[
 \fr(A,B)=\min_Q\Delta_Q(A,B),\qquad
 \per(A,B)=\min_P\Delta_P(A,B)=\min_P\norm{A-PBP^\top}_\square .
\]
For graphs we use their adjacency matrices. The minima exist by
compactness. The first is the fractional cut distance of equal-mass
step kernels: intersections of the two partitions have masses
$Q_{ij}/n$, and any such array is realized by subdividing their
parts. On the refinement it suffices to use unions of cells, by
maximizing a bilinear form over two boxes. Equivalently one may
take the infimum over common integer blowups: rational doubly
stochastic matrices are dense by the Birkhoff--von Neumann
theorem, and a common denominator realizes a rational overlay by
a permutation of the copies.

In 2008, Lov\'asz conjectured that $\per(G,H)\le C\fr(G,H)$ for
some absolute constant $C$ and all simple graphs $G,H$ of the same
order \cite[Conjecture~1]{open}. In his 2012 monograph
he proposed the following sharper bound.

\begin{conjecture}[Lov\'asz {\cite[Conjecture~9.28]{book}}]
For simple graphs $G,H$ of equal order,
\[
                 \per(G,H)\le 2\fr(G,H).
\]
\end{conjecture}

We prove that such a constant exists but that $C=2$ does not suffice.
Our upper bound applies to any given coupling of two real symmetric
matrices.

\begin{theorem}\label{thm:main}
For every $A,B,Q$ as above there is a permutation matrix $P$ with
\[
                \Delta_P(A,B)\le C\Delta_Q(A,B)
\]
for an absolute constant $C$. For rational input such a permutation
can be found deterministically in polynomial time in the binary input
length. On the other hand,
\[
 \sup_{G,H}\frac{\per(G,H)}{\fr(G,H)}
                 \ \ge\ \sqrt{2+\sqrt5},
\]
where the supremum ranges over simple graphs of equal order and
positive fractional distance.
\end{theorem}

Borgs, Chayes, Lov\'asz, S\'os and Vesztergombi
\cite[Theorem~2.3 and Section~5.1]{BCLSV} proved the bound
$32\fr^{1/67}$ for edge weights in $[-1,1]$ with equal vertex
weights and discussed a possible linear bound. For simple graphs,
Breitung, Gervens and Grohe \cite[Proposition~10 and
Theorem~11]{BGG} give a lower bound of two and an upper bound of
order $x\log(e/x)\log(e\log(e/x))$ at fractional distance $x>0$.
For a supplied coupling of simple graphs, their Theorem~38 gives
a rounding loss of $O(\log n\log\log n)$. Their argument uses thin
matchings, as studied by Haqi and Oveis Gharan \cite[Theorem~1.4]{HG},
to control linear tests by their level sets. We use level sets to
control an intermediate fractional network and electrical energy
to round the flow.

\subsection{Pairing integral demands}

Consider a finite undirected network with positive conductances $c_e$
and Laplacian $L$. Write $d_{ij}=\mathbf e_i-\mathbf e_j$ and
orient each edge arbitrarily to obtain its incidence column $x_e$. Thus
\[
 L=\sum_e c_e x_e x_e^\top,\qquad
 f^\top Lf=\sum_{ij}c_{ij}(f_i-f_j)^2,
\]
where each edge is counted once. A demand $b$ is balanced if its
sum in each component is zero. Its energy is
$\En_L(b)=b^\top L^\dagger b$, using the inverse on the orthogonal
complement of component constants and zero on the kernel.

For integral $b$, list $b_i$ positive units at each vertex with
$b_i>0$, and $-b_j$ negative units where $b_j<0$. A pairing $M$
matches positive to negative units within each component. Pairs
may repeat and need not be edges.

\begin{theorem}[Electrical pairing]\label{thm:pair}
For every balanced integral demand there is one pairing $M$ such
that, simultaneously for all real potentials $f$,
\begin{equation}\label{eq:pair}
 \sum_{ij\in M}|f_i-f_j|
       \ \le\ K\sqrt{\En_L(b)\,f^\top L f}
\end{equation}
with an absolute $K$. Equivalently, the same pairing satisfies
\begin{equation}\label{eq:sign}
 \En_L\left(\sum_{a\in M}\sigma_a d_a\right)\le K^2\En_L(b)
       \qquad(\sigma_a\in\{-1,1\}),
\end{equation}
where each pair is initially oriented from positive to negative.
\end{theorem}

Write $\kE$ for the least admissible $K$, and $\CS,\CW$ for the
least comparison constants for simple graphs and real symmetric
matrices, respectively. Using the minimum fractional cost or all
given couplings gives the same constants. Let $K_G$ be the real
Grothendieck constant, in the normalization of
Section~\ref{sec:rows}.

\begin{theorem}[Comparison of the constants]\label{thm:constants}
\[
          \kE\ \le\ \CS\ \le\ \CW\
                  \le\ 4(2K_G\kE+1).
\]
\end{theorem}

In fact, keeping one of the three terms in the comparison as a
rectangle rather than passing to signs gives the slightly stronger
upper bound $8K_G\kE+1$ in \eqref{eq:tel}.

Rounding a single unit of flow on an edge of small conductance can
be expensive. We first remove weak cuts without accumulating losses
across scales (Section~\ref{sec:weak}). A spectral reweighting then
controls the sum of reciprocals of the surviving conductances
(Section~\ref{sec:round}). In Section~\ref{sec:rows} we use a
factorization lemma twice: first to choose the conductances in the
proof of Theorem~\ref{thm:pair}, then to turn bounds on absolute
row deviations into a quadratic energy bound.

In the reverse direction a constant loss
would obscure the distinction between two and $\sqrt{2+\sqrt5}$.
We realize energy by binary observations and use many complementary
copies to obtain the \emph{same} limiting conversion factor on both
sides (Section~\ref{sec:binary}). A recursive family gives the
lower bound in Section~\ref{sec:family}. Section~\ref{sec:algorithm}
gives the algorithm and its bit complexity.

\subsection{Energy identities}

For every balanced $z$,
\begin{align}
 \En_L(z)
 &=\max_f(2z^\top f-f^\top Lf)
   =\max_{f:\,f^\top Lf\le1}(z^\top f)^2 \notag\\
 &=\min_{\df u=z}\ \sum_e u_e^2/c_e,
 \qquad \df u=\sum_e u_e x_e.                       \label{eq:dual}
\end{align}
The first two identities follow by completing the square and
duality on the complement of the constants. The current
$u_e=c_e x_e^\top L^\dagger z$ has divergence $z$ and is orthogonal
to circulations in the inverse-conductance inner product, giving
the last equality. Maximizing $\sum_{a\in M}\sigma_a d_a^\top f$
over signs now proves the equivalence of \eqref{eq:pair} and
\eqref{eq:sign}. In \eqref{eq:sign} the flow may be chosen anew
for each signing. By Cauchy--Schwarz, componentwise bounds with
the same $K$ give \eqref{eq:pair} on the whole network.

\section{Removing weak cuts}\label{sec:weak}

For capacities $w$ on unordered pairs, let $w(S)$ denote the
capacity of the cut with shore $S$, and write $b(S)=\sum_{i\in S}b_i$.
We say $w$ carries $b$ if $|b(S)|\le w(S)$ for all $S$. Equivalently
there is a flow of divergence $b$ bounded in absolute value by $w$:
attach a source and a sink for the two signs of demand and use
max-flow min-cut. Parallel capacities are added.

\begin{lemma}\label{lem:weak}
If $w$ carries an integral demand $b$, there are capacities $P$
on the same vertices, possibly on new pairs, carrying $b$ and satisfying
\[
                     P(S)\le10 w(S)\quad\text{for every }S.
\]
Every nonsingleton component of $P$ has minimum cut at least $1/80$.
\end{lemma}

\begin{proof}
Put $\delta=1/10$ and $a=\delta/8$. We use induction on the number
of vertices. A singleton or a network with all nontrivial cuts of
capacity at least $\delta$ needs no change. Otherwise choose an
inclusion-minimal nonempty proper set $C$ with $w(C)=\kappa<\delta$.
Integrality gives $b(C)=0$. Write $q$ for the network induced on
$C$, with cuts measured inside $C$. For $\varnothing\ne B\subsetneq C$,
\begin{equation}\label{eq:qmin}
 q(B)=\tfrac12\bigl(w(B)+w(C\setminus B)-\kappa\bigr)>\delta/2 .
\end{equation}

The induced graph on the exterior need not carry its demands. We
shall preserve the through traffic of a feasible flow and still
reserve sufficient internal capacity to settle the demands in $C$.
Fix such a flow $u$ in $w$, with $u_{ij}$ positive for flow from
$i$ to $j$. Set
\[
 g_i=-\sum_{j\notin C}u_{ij}\quad(i\in C),\qquad
 g(C)=0,\qquad T=\sum_{i\in C}(g_i)_+\le\kappa/2.
\]
A flow inside $C$ of divergence $g$ cancels the crossing divergence
at every vertex. For a singleton use the zero flow and no internal
output. Otherwise call a nonempty proper $B\subset C$ tight if
$q(B)-g(B)<a$. Protect every internal edge crossing a tight cut.
Keep full capacity on protected edges and $4/5$ of capacity on all
other edges. These capacities carry $g$: if either shore is tight
use \eqref{eq:qmin}, and otherwise use
$q(B)\ge |g(B)|+a$ and $|g(B)|\le T\le4a$. Choose a flow $z$
within these reduced capacities.

Partition $C$ into classes of identical membership in the tight
sets. We claim that every class $A$ satisfies
\begin{equation}\label{eq:class}
                      q(A)\le4(T+a)\le 5\delta/2 .
\end{equation}
Take a minimal subfamily covering the union of the tight sets
disjoint from $A$. If it contains three distinct members
$B_1,B_2,B_3$, each has a nonempty private part $D_i$ among the
three, by minimality. Write $V_j$ for the set of points in at
least $j$ of them. Edge by edge,
\[
         \sum_{i=1}^3 q(D_i)+q(V_3)\le\sum_{i=1}^3 q(B_i).
\]
Indeed the right side charges the size of the symmetric difference
of the two membership sets. Distinct singleton memberships cost
two, as do a singleton and the full set; all other changes on
the left cost at most one and require different memberships.
Each $D_i$ misses $A$, so \eqref{eq:qmin} and tightness imply
\[
 3\delta/2+q(V_3)<3a+\sum_{j=1}^3 g(V_j)
       \le 3a+2T+q(V_3)\le 11\delta/8+q(V_3),
\]
a contradiction. Thus two such sets suffice. The complements of
the tight sets containing $A$ satisfy the same argument with $-g$.
Together at most four sets of boundary at most $T+a$ cover
$C\setminus A$ and miss $A$, proving \eqref{eq:class}.

Split each class recursively along any internal cut of capacity
less than $a$, always using the induced $q$-network. At a split of
$D$ into $D_1,D_2$ we have
$q(D_1)+q(D_2)<q(D)+2a$ and each child has boundary greater than
$\delta/2$ in $C$. The boundary therefore decreases along every
branch. For a final piece $D$,
\[
             w(D)\le\kappa+5\delta/2<1/2.
\]
Thus $b(D)=0$. For $U\subseteq D$ with $b(U)\ne0$, its cut
inside $D$ has capacity at least
$|b(U)|-w(D)\ge |b(U)|/2$. Take as $P_C$ twice the induced
capacities on each final piece, with nothing between pieces. This
carries the internal demands, has the required minimum cuts and
uses only unprotected edges.

Combine $z$ and the crossing flow. Decompose this traffic into paths
with endpoints outside $C$ and internal vertices in $C$, and cycles:
split exterior incidences into terminals and extract paths by
successively subtracting bottlenecks. Discard cycles and replace each
path by an edge of the same capacity as the path flow, omitting loops.
Adding these edges to the exterior induced network gives $w'$ carrying
the exterior demands. For every shore $S$,
\[
       w'(S\setminus C)+\tfrac1{10}P_C(S\cap C)\le w(S).
\]
A shortcut crossing the cut uses at least one crossing edge on its
path. On the internal edges used by $P_C$ the paths consume at most
$4/5$ and $P_C/10$ consumes $1/5$. The coefficient of $w'$ is
one. Hence applying induction to $w'$ and adjoining $P_C$ proves
the lemma without multiplying the loss at successive steps.
\end{proof}

\section{Controlling the cost of integral flow}\label{sec:round}

We now have a lower bound on cut capacities. The conductances used
to measure energy need not be those capacities. We first show how
a minimum cut bound controls an effective resistance sum, and then
reweight the edges so that rounding is affordable in the new energy.

\subsection{A second moment of effective resistances}

Let $c_e>0$ on a connected network, with Laplacian $L$. Write
$R_{ij}=d_{ij}^\top L^\dagger d_{ij}$, and abbreviate $R_e=R_{ij}$
on an edge. Below $\operatorname{mst}(R)$ is the weight of a
minimum spanning tree in the \emph{complete} graph with these
resistance weights.

\begin{lemma}\label{lem:res}
If capacities $P_e$ on the network have minimum cut at least $a>0$,
then, with $A=\sum_e P_e^2/c_e$,
\[
   S:=\sum_e c_e R_e^2\ \le\ 2\operatorname{mst}(R),
       \qquad S\le 16A/a^2 .
\]
\end{lemma}

\begin{proof}
Eliminate a vertex $v$ by minimizing the potential energy over its
value. If $d$ is its weighted degree, put $p_i=c_{vi}/d$ (zero
for nonneighbours) and $q=1/d$. The remaining network gains
conductance $dp_i p_j$ on each unordered pair $ij$, by expanding
the weighted variance at $v$. By \eqref{eq:dual} all remaining
resistances are unchanged.

Set $x_i=(L^\dagger)^{1/2}\mathbf e_i$, so that
$R_{ij}=\|x_i-x_j\|^2$. Put $m=\sum_i p_i x_i$ and $y_i=x_i-m$
for $i\ne v$. Since
$\mathbf e_v-\sum_i p_i\mathbf e_i=L\mathbf e_v/d$,
$x_v-m$ has squared norm $q$ and is orthogonal to all remaining
differences. In particular $R_{vi}=q+\|y_i\|^2$.
Let $Y,Y'$ be independent with law $\sum_i p_i\delta_{y_i}$,
$V=\E\|Y\|^2$ and $T=\E YY^\top$. The decrease in $S$ is
\begin{align*}
 d\left(\E(q+\|Y\|^2)^2-\tfrac12\E\|Y-Y'\|^4\right)
  &=d\left(q^2+2qV-V^2-2\tr(T^2)\right)\\
  &\le 2q ,
\end{align*}
where centering kills the terms linear in either independent vector,
and $\E\langle Y,Y'\rangle^2=\tr(T^2)$. Eliminate leaves of a fixed
minimum spanning tree one by one. At each step $q$ is at most the
resistance to the tree parent, which is still its original value.
Telescoping proves the first assertion.

At threshold $t$ let $k(t)$ count the components after retaining
all pairs of resistance at most $t$. Kruskal's algorithm gives
$\operatorname{mst}(R)=\int_0^\infty(k(t)-1)\,dt$: a minimum
tree built in increasing order has exactly $k(t)-1$ edges above
$t$. If $k(t)\ge2$, the total $P$-capacity on edges above $t$ is
at least $ak(t)/2$ by summing component cuts. Consequently
\[
 S\le (4/a)\sum_e P_e R_e\le (4/a)\sqrt{AS},
\]
as claimed.
\end{proof}

\subsection{Spectral reweighting with reciprocal cost}

A bound on the number of retained edges alone does not control the
energy of integer rounding: an edge of tiny conductance may be
expensive even for one unit. We use two moving matrix barriers, in
the spirit of Batson, Spielman and Srivastava \cite{BSS}. More
specifically, the update is related to the online row sampling
algorithm of Cohen, Musco and Pachocki \cite[Section~4, Figure~3]{CMP}:
both barriers advance by multiples of the original summand and the
two inverse slacks govern the probability of retaining it.
Here the whole matrix is known at the outset. We use a potential
of \emph{squared} inverse quadratic forms to control the reciprocal
weights and choose each update deterministically.

\begin{lemma}\label{lem:barrier}
Let $L=\sum_e c_e x_e x_e^\top$ be positive definite, with nonzero
real vectors $x_e$ and $c_e>0$. Put $R_e=x_e^\top L^{-1}x_e$.
There are weights $d_e\ge0$ with
\begin{equation}\label{eq:barrier}
 \tfrac3{10}L\preceq L'=\sum_e d_e x_e x_e^\top\preceq\tfrac{17}{10}L,
 \qquad
 \sum_{e:d_e>0}1/d_e\le4000\sum_e c_e R_e^2 .
\end{equation}
Each positive $d_e$ may be taken to be $c_e$ times a nonnegative
power of two.
\end{lemma}

\begin{proof}
Write $\alpha=2/5$, $\epsilon=3/20$. Let $A_0$ be the current
matrix, initially $L$, and $U$ the sum of the \emph{original}
summands already processed. Maintain positive definite slacks
\[
 H=A_0-\tfrac7{10}L+\alpha U,\qquad
 J=\tfrac{13}{10}L+\alpha U-A_0 .
\]
For the next vector $x=x_e$, $c=c_e$, set
$g=\max(x^\top H^{-1}x,x^\top J^{-1}x)$. Round
$\min(1,cg/\epsilon)$ upwards to the smallest number $p$ of the
form $2^{-j}$, $j\ge0$, that is no smaller. Consider setting $d_e$
to $c/p$ with probability $p$, and to zero otherwise. Update $A_0$
by $(d_e-c)xx^\top$ and $U$ by $cxx^\top$. Either slack $B$
receives an increment $t xx^\top$, where
$t=\alpha c\pm(d_e-c)$. If $p=1$ both increments are positive.
Otherwise $|t|g\le(1+\alpha)\epsilon=0.21$, preserving positivity.

For fixed $u$ put $Q=u^\top B^{-1}u$, $r=x^\top B^{-1}x$ and
$h=(u^\top B^{-1}x)^2\le Qr$. The rank-one inverse formula gives
\[
 \left(u^\top(B+t xx^\top)^{-1}u\right)^2
   =\left(Q-\frac{t h}{1+tr}\right)^2
   \le Q^2-2Qh\,t+5Qh\,r t^2
\]
when $p<1$, since $2/0.79+1/0.79^2<5$. Conditionally on the
previous choices,
\[
 \E t=\alpha c,\qquad
 r\E t^2=rc^2(\alpha^2+1/p-1)\le\epsilon c.
\]
As $5\epsilon<2\alpha$, the expected square cannot increase. This
also holds for $p=1$ by monotonicity of the inverse.

The expected reciprocal charge for the current edge, counted only
on survival, is $p^2/c\le4cg^2/\epsilon^2$. Add to the charges
already incurred the potential
\[
 \frac4{\epsilon^2}\sum_{\text{unprocessed }e}c_e
 \left[(x_e^\top H^{-1}x_e)^2+(x_e^\top J^{-1}x_e)^2\right].
\]
The term removed pays for the expected charge, and the other terms
do not increase in expectation. At each step choose an outcome of
positive probability not increasing this total. Initially both
slacks are $3L/10$, so the total is at most
$8(0.3)^{-2}\epsilon^{-2}\sum c_eR_e^2<4000\sum c_eR_e^2$.
At the end $U=L$ and positivity of both slacks gives the spectral
bounds.
\end{proof}

\subsection{Rounding after reweighting}

\begin{lemma}\label{lem:strong}
Suppose $P$ carries the integral demand $b$ and every nonsingleton
component has minimum cut at least $1/80$. Give its positive edges
arbitrary positive conductances $c_e$, with Laplacian $L$. There
is a pairing $M$ within the components satisfying
\[
 \sum_{ij\in M}|f_i-f_j|
          \le252\sqrt{A\, f^\top Lf},\qquad
               A=\sum_e P_e^2/c_e ,
\]
for all $f$.
\end{lemma}
\begin{proof}
Work on a nonsingleton component; the results add by
Cauchy--Schwarz. Ground a vertex by deleting its coordinate in
each incidence column. This makes the Laplacian positive definite,
and the inverse quadratic form on a reduced demand equals its
energy by \eqref{eq:dual}, as the potential may be shifted to zero
at the ground. Apply Lemma~\ref{lem:barrier} to these columns.
The spectral bounds also hold on ungrounded potentials. The new
network remains connected. By Lemma~\ref{lem:res},
\[
 \sum_{e:d_e>0}1/d_e\le4000\cdot16\cdot80^2 A .
\]
A flow bounded by $P$ costs at most $A$ in $c$. In the new network
the electrical flow $u$ for $b$ thus costs $E'\le(10/3)A$, by
\eqref{eq:dual}. Use only edges with $d_e>0$ below.

On each interval $[\lfloor u_e\rfloor,\lceil u_e\rceil]$ interpolate
the square linearly. At $u_e$ the increase over $u_e^2$ is
$\{u_e\}(1-\{u_e\})\le |u_e|$. Round without increasing the interpolated cost
by cycle adjustments: whenever fractional edges
remain, their graph has no vertex of degree one, since the divergence
is integral. On a cycle move in the circulation direction of
nonpositive slope until another edge becomes integral. This gives
an integral flow $v$ with
\[
 \sum_e v_e^2/d_e
 \le E'+\sum_e |u_e|/d_e
 \le E'+\sqrt{E'\sum_e 1/d_e}.
\]
Remove directed cycles and decompose the remaining flow into unit
paths. Their endpoints give the pairing. By the triangle inequality
along paths and Cauchy--Schwarz,
\[
 \sum_{ij\in M}|f_i-f_j|
 \le\sum_{e=ij} |v_e|\,|f_i-f_j|
 \le\left(\sum_e v_e^2/d_e\right)^{1/2}\sqrt{f^\top L'f},
\]
where the sum is over retained edges. The squared constant is at most
\[
 \tfrac{17}{10}
 \left(\tfrac{10}{3}
    +\sqrt{\tfrac{10}{3}\cdot4000\cdot16\cdot80^2}\right)<252^2 .
\]
\end{proof}

\section{From scalar tests to a pairing}\label{sec:rows}

For vectors $X_i$ in a real finite-dimensional space and a symmetric
set $\mathcal B$ of linear tests, write
\[
 D_X(w)=\sup_{t\in\mathcal B}\sum_{ij}w_{ij}
             |\langle X_i-X_j,t\rangle|,
\]
summing over unordered pairs. In the application to matrices the
tests form a cube. To obtain \eqref{eq:pair} we will instead use
the unit ball of an energy space. In both cases we need a quadratic
bound holding for \emph{all} tests with the same weights.

\begin{lemma}\label{lem:factor}
Let $r_e$ be a nonempty finite list of vectors and $\mathcal T$
a compact convex set of positive semidefinite matrices containing
a positive definite matrix. Suppose
\[
       \max_{T\in\mathcal T}\sum_e\sqrt{r_e^\top T r_e}\le B .
\]
There are probabilities $p_e\ge0$, positive on nonzero vectors,
such that
\[
       \sum_{r_e\ne0}r_e^\top T r_e/p_e\le B^2
                        \qquad(T\in\mathcal T).
\]
\end{lemma}
\begin{proof}
Ignore zero vectors, the all-zero case being immediate. At a
maximizer $T_0$ all $s_e=\sqrt{r_e^\top T_0 r_e}$ are positive:
mixing in proportion $\eta$ of a positive definite matrix would
gain order $\sqrt\eta$ at a zero term and lose at most order
$\eta$ elsewhere. The derivative toward $T$ is nonpositive, so
$\sum r_e^\top T r_e/s_e\le\sum s_e$. Take $p_e=s_e/\sum s_e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Work in one connected component with $b\ne0$. Use the absolute
values $w_e$ of its electrical flow and apply Lemma~\ref{lem:weak}.
Integrating the cut inequality over level sets of a scalar potential
gives
\begin{equation}\label{eq:layer}
 \sum_{ij}P_{ij}|f_i-f_j|\le10\sum_{ij}w_{ij}|f_i-f_j|.
\end{equation}
The same inequality holds with Euclidean distances in place of
absolute differences: project all the vectors on a common standard
Gaussian and take expectations, using
$\E|\langle Z,v\rangle|=\sqrt{2/\pi}\|v\|$.

Ground one coordinate and consider
$\mathcal T=\{T\succeq0:\tr(LT)\le1\}$ for the grounded original
Laplacian. With reduced incidence columns $d_{ij}$,
$\sqrt{d_{ij}^\top T d_{ij}}$ is the distance between two columns
of $T^{1/2}$, using zero for the ground. Thus the vector version
of \eqref{eq:layer} and Cauchy--Schwarz give
\[
 \sum_{ij} P_{ij}\sqrt{d_{ij}^\top T d_{ij}}
 \le 10\sqrt{\En_L(b)}\sqrt{\tr(LT)}.
\]
Apply Lemma~\ref{lem:factor} to the vectors $P_{ij}d_{ij}$ on
positive pairs, and give these pairs conductances $P_{ij}^2/p_{ij}$.
Their Laplacian $\widetilde L$ satisfies
\[
                 f^\top\widetilde Lf
              \le100\En_L(b)\, f^\top L f
\]
by using $T=ff^\top/(f^\top Lf)$ for nonconstant potentials
shifted to vanish at the ground. The quantity $A$ of
Lemma~\ref{lem:strong} is now $\sum p_{ij}=1$. That lemma gives
\eqref{eq:pair} with $K=2520$.
\end{proof}

\subsection{Rows and the cut distance}

For an $m$ by $l$ real array $R$ let
\[
 D(R)=\max_{\|t\|_\infty\le1}\|Rt\|_1
      =\max_{s_i,t_j\in\{-1,1\}}\sum_{ij} R_{ij}s_i t_j .
\]
By the real Grothendieck inequality, replacing $s_i t_j$ by inner
products of arbitrary real unit vectors costs at most a factor $K_G$,
defined as the least such constant. See \cite{Groth,Pisier}.
We recall a bound for this constant in Section~\ref{sec:algorithm}.

\begin{lemma}\label{lem:rows}
Given two lists of real row vectors $x_1,\ldots,x_n$ and
$y_1,\ldots,y_n$ of equal dimension, put
\[
 D_Q=\max_{\|t\|_\infty\le1}
              \sum_{ij}Q_{ij}|\langle x_i-y_j,t\rangle|.
\]
For any doubly stochastic $Q$ there is a permutation matrix $P$
with $D_P\le K_G\kE D_Q$.
\end{lemma}
\begin{proof}
Use the matrix $R$ with rows $r_{ij}^\top=Q_{ij}(x_i-y_j)^\top$
for $Q_{ij}>0$, viewing the vectors as columns in inner products.
Then $D(R)=D_Q$. For any positive semidefinite $T$ with unit
diagonal write $T_{kl}=\langle u_k,u_l\rangle$ with unit vectors
$u_k$. We have
\begin{equation}\label{eq:grothfactor}
 \sum_e \sqrt{r_e^\top T r_e}
    =\sum_e\Big\|\sum_k R_{ek}u_k\Big\|\le K_G D(R)
\end{equation}
by testing each sum against its own norming vector. Use
Lemma~\ref{lem:factor} on this compact set, adding a total mass at
most $\eps$ to make the weights positive on zero rows, without
reducing the other weights.

On the two disjoint lists assign conductance $Q_{ij}^2/p_{ij}$
to each supported pair. The flow $Q$ has unit positive and negative
demands, and energy cost $\sum p_{ij}\le1+\eps$. A test $t$ gives
potentials $\langle x_i,t\rangle,\langle y_j,t\rangle$ on the two
lists. Their energy is at most $K_G^2D_Q^2$ by the lemma with
$T=tt^\top$ for sign vectors $t$, hence for the whole cube by
convexity. Apply Theorem~\ref{thm:pair} and minimize over the
finitely many permutations before letting $\eps\downarrow0$.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{thm:constants}]
Use the rows
\[
 x_i(k,l)=Q_{kl}A_{ik},\qquad y_j(k,l)=Q_{kl}B_{jl}.
\]
Then $D_Q$ is the unnormalized sign norm on the refinement in
\eqref{eq:cost}. Splitting both signs into positive and negative
parts gives $D_Q\le4n^2\Delta_Q$. Let $P$ be given by
Lemma~\ref{lem:rows}, with permutation $\pi$.

Choose $i,k$ independently uniformly, put $j=\pi(i),m=\pi(k)$,
and independently given $i,k$ sample $h,l$ with probabilities
$Q_{hj}$ and $Q_{kl}$, respectively. In the rectangle test
$s(i)t(k)$, where $s,t$ are indicators, telescope along
\[
                  A_{ik},\quad B_{jl},\quad A_{hk},\quad B_{jm}.
\]
The first difference costs at most $D_P/n^2$, using the column
test $(k,l)\mapsto t(k)$. The last costs the same by symmetry,
using $(h,j)\mapsto s(\pi^{-1}j)$ after interchanging axes.
For the middle difference, $(h,j)$ and $(k,l)$ are independent
with common law $Q/n$, and the test is an ordinary rectangle on
these pairs. Thus this term costs only $\Delta_Q$. Consequently
\begin{equation}\label{eq:tel}
       \Delta_P\le 2D_P/n^2+\Delta_Q
            \le (8K_G\kE+1)\Delta_Q .
\end{equation}
This implies the stated bound, including the case $\Delta_Q=0$.
Clearly $\CS\le\CW$.
\end{proof}

\section{Realizing an electrical obstruction by simple graphs}
\label{sec:binary}

Fix a connected network and a nonzero balanced integral demand $b$.
Write $\En=\En_L$, and list the positive and negative units at
vertices $u_1,\ldots,u_n$ and $v_1,\ldots,v_n$, with repetitions.
Define
\[
 J_b=\min_\pi\max_{s_i=\pm1}
        \En\left(\sum_i s_i d_{u_i v_{\pi(i)}}\right).
\]
We will show
\begin{equation}\label{eq:reverse}
                      \CS\ge\sqrt{J_b/\En(b)}.
\end{equation}
By \eqref{eq:sign} and the component reduction this will finish
Theorem~\ref{thm:constants}. It suffices to work with positive
rational conductances, because grounded inverses are continuous
on a fixed connected support and both extrema are finite.

\subsection{A coupling and a binary representation}

Orient the electrical flow of $b$ down its potential, omitting zero
currents. It is acyclic. Split its paths among the terminal units by
adjoining a source and a sink with one unit arc for each terminal
unit, then extracting paths by subtracting bottlenecks. The path
weights give a doubly stochastic matrix $Q$ between the lists. For
every choice of coefficients $|s_{ij}|\le1$,
\begin{equation}\label{eq:flow}
 z(Q,s)=\sum_{ij}Q_{ij}s_{ij}d_{u_i v_j}
             \quad\text{satisfies}\quad \En(z(Q,s))\le\En(b).
\end{equation}
Multiply each path flow by its endpoint coefficient. On each edge
the new absolute current is at most the original one, since the
paths originally used only one direction.

We use the two-component forest formula for effective resistance
in quadratic form. This is a matrix-tree identity (compare
\cite{Chaiken}); we give the determinant argument to fix the
normalization.

\begin{lemma}\label{lem:bits}
For rational conductances there is a random vector
$X\in\{0,1\}^{V}$ of rational law, invariant
in distribution under complementation, and a constant $\kappa>0$
such that $\E(a^\top X)^2=\kappa\En(a)$ for all zero-sum $a$.
\end{lemma}

\begin{proof}
Choose a spanning forest with two components with probability
proportional to the product of its conductances, then take the
indicator of either component with equal probabilities. To check
the formula, ground one vertex, using bars for deleted coordinates.
The coefficient of $t$ in
$\det(\bar L+t\bar a\bar a^\top)$ is $\det(\bar L)\En(a)$.
Apply Cauchy--Binet to the matrix of reduced incidence columns
weighted by $\sqrt{c_e}$ and the additional column $\sqrt t\,\bar a$.
The linear coefficient is a sum over sets of $|V|-2$ edges.
A cycle gives zero; otherwise there are two tree components. Up to
sign the unweighted determinant with last column $\bar a$ equals
the sum of $a$ on the component missing the ground. Indeed, its
linear functional vanishes on the span of the forest columns,
which has codimension one and is killed by this sum. On a unit
vector in that component the absolute determinant is one by adding
an edge to the ground and eliminating leaves. The two component
sums have equal squares. Hence $\kappa$ is $\det(\bar L)$ divided
by the total weight of two-component forests.
\end{proof}

\subsection{Making the rectangle calculation exact}

We use complementary layers to make the row and column sums vanish.
This gives an exact conversion between the sign and rectangle norms.
Pairing the layers at random will give the same asymptotic conversion
from second to first moments for the two bounds. Let $k$ be even.
Pair the layers uniformly at random. For each pair independently,
put a copy of $X$ on the first layer and its complement on the
second, using a fixed order within each pair. Denote the resulting
vectors by $X_1,\ldots,X_k$. Realize their rational joint law as
the uniform law on a list of $m$ markers, repeating outcomes as
necessary.

In each of two graphs take $kn$ core vertices $(\ell,i)$ and these
$m$ markers. At a marker with the indicated outcome the incidence
of $(\ell,i)$ is $X_\ell(u_i)$ in the first graph and $X_\ell(v_i)$
in the second. For the moment there are no other edges. Consider
couplings $Q_\ell$ within layers, fixing the markers. In the
refinement, the rectangular difference from core to markers has
entries
\[
                  X_\ell(u_i)-X_\ell(v_j)
\]
at row $(\ell,i,j)$ of weight $(Q_\ell)_{ij}$ and marker of weight
one. Each row sums to zero by complement symmetry. Each weighted
column sum is $\sum_\ell b^\top X_\ell=0$, since the layers are
paired and $b$ has sum zero.

For this rectangle the unnormalized cut norm is exactly one quarter
of the sign norm, by expanding both signs as twice indicators minus
one. Adding the transpose block doubles the cut norm: the triangle
inequality gives the upper bound, and using the union of the
extremizing core and marker sets on both axes gives equality.
Maximizing first over marker signs, we obtain the unnormalized
symmetric cut cost
\begin{equation}\label{eq:rect}
 \frac m2\max_s \E\abs{\sum_{\ell=1}^k z_\ell^\top X_\ell},
 \qquad z_\ell=\sum_{ij}(Q_\ell)_{ij}s_{\ell ij}d_{u_i v_j}.
\end{equation}
Here $s_{\ell ij}=\pm1$ are fixed \emph{before} taking the
expectation.

\subsection{An asymptotically lossless comparison}

For at most $k$ independent centered real summands bounded in absolute
value by $B$ and with total variance $V$, their sum $Y$ satisfies
\begin{equation}\label{eq:smooth}
              \E|Y|=\sqrt{2/\pi}\sqrt V+O(B k^{1/3}).
\end{equation}
To see this, replace $|x|$ by $\sqrt{x^2+\eta^2}$ with uniform error
at most $\eta$ and third derivative bounded by $3/\eta^2$.
Replace each variable in turn by an independent centered normal
of the same variance. Taylor expansion about the remaining sum
cancels the first two orders; the third absolute moments are
$O(B^3)$. The total error is $O(\eta+kB^3/\eta^2)$. Take
$\eta=B k^{1/3}$ if $B>0$. The estimate is uniform even if $V$
is small.

For the fractional overlay use $Q_\ell=Q$ from \eqref{eq:flow}.
Fix the signs. Conditional on the pairing of layers, each pair
$(\ell,r)$ contributes an independent centered term
$(z_\ell-z_r)^\top X$ of variance $\kappa\En(z_\ell-z_r)$,
bounded in absolute value by $2n$. Each pair occurs with probability
$1/(k-1)$, so the mean total variance is
\[
 \frac{\kappa}{k-1}\sum_{\ell<r}\En(z_\ell-z_r)
   =\frac{k\kappa}{k-1}\sum_\ell\En(z_\ell-\bar z)
   \le\frac{k^2\kappa}{k-1}\En(b),
 \qquad \bar z=k^{-1}\sum_\ell z_\ell.
\]
Here we used the squared-norm identity and \eqref{eq:flow}.
By \eqref{eq:smooth} and concavity of the square root, the maximum
expectation in \eqref{eq:rect} is at most
\begin{equation}\label{eq:fracbound}
     \sqrt{2\kappa/\pi}\,\frac{k}{\sqrt{k-1}}\sqrt{\En(b)}
                              +O_n(k^{1/3}).
\end{equation}

Now let the $Q_\ell$ be arbitrary permutation matrices. On each
layer choose signs with $\En(z_\ell)\ge J_b$. Multiply all signs
on layer $\ell$ by an independent fair sign $\xi_\ell$ independent
of the marker. The maximum in \eqref{eq:rect} is at least this
average. Conditional on the pairing, the terms
$(\xi_\ell z_\ell-\xi_r z_r)^\top X$ are independent over pairs,
and now the total variance is exactly $\kappa\sum_\ell\En(z_\ell)$:
the mixed terms vanish upon averaging the signs. Hence the maximum
expectation is at least
\begin{equation}\label{eq:perbound}
              \sqrt{2\kappa/\pi}\sqrt{kJ_b}-O_n(k^{1/3}).
\end{equation}

\subsection{Enforcing the labels}

To exclude unwanted permutations we separate degrees, as in
\cite[Lemmas~22 and~33]{BGG}. Here we must fix each marker, but
allow permutations \emph{within} each layer.
Give the $k$ layers and $m$ individual markers distinct
labels $1,\ldots,k+m$. Choose an integer $D>10(nkm+nk+m+1)$.
In both graphs adjoin a clique of size $(k+m+2)D$, joining each
vertex of label $j$ to the first $jD$ clique vertices. The degrees
of label $j$ lie in $[jD,jD+nk+m]$, and clique degrees are at
least $(k+m+2)D-1$. A permutation mixing classes costs more than
$2nkm$ by testing one row against all vertices. A class-preserving
permutation fixing the clique costs at most $2nkm$. Thus every
optimal permutation preserves all labels, and even if it permutes
the clique the subsquare off the clique gives the lower bound
\eqref{eq:rect}. Our chosen fractional coupling fixes the clique
and incurs no further cost.

Both graphs are finite and simple. For large even $k$ the permutation
cost is positive by \eqref{eq:perbound}, so \eqref{eq:tel} gives
positive fractional distance. Dividing the bounds, the common factor
$m/2$ and the normalization by the squared order cancel. Letting
$k$ tend to infinity gives \eqref{eq:reverse}.

\section{A family exceeding the factor two}\label{sec:family}

We construct networks on an even number of vertices with balanced
demands $b_i=\pm1$. Temporarily allow \emph{all} perfect matchings
of the vertices, even matches of equal demands. Write $J$ for the
minimum, over these matchings, of the maximum energy of a sign vector
opposite on each matched pair. Thus $J_b\ge J$. The relaxation is
needed because the matching induced by one step of the construction
need not respect the previous signs.

Let $d_i$ be the weighted degrees and $D=\sum_i1/d_i$. For $x>0$
replace each vertex $i$ by a triple $C_i,U_i,V_i$. Join $C_i$ to
$U_i,V_i$ with conductance $xd_i/2$ each. Replace each old edge
$ij$ by the four edges between $\{U_i,V_i\}$ and $\{U_j,V_j\}$ of
conductance $c_{ij}/4$ each. The new demands on the triple are
$(-b_i,b_i,b_i)$. With primes denoting the new network and
$p=1/x+4/(x+1)$, we have
\begin{equation}\label{eq:rec}
    D'=pD,\qquad \En'(b')=\En(b)+D/x,\qquad J'\ge J+pD.
\end{equation}

Indeed the degrees at $C_i,U_i,V_i$ are respectively
$xd_i,(x+1)d_i/2,(x+1)d_i/2$.
For any zero-sum $z$ on the new vertices put
$\widetilde z_i=z_{C_i}+z_{U_i}+z_{V_i}$. Then
\begin{equation}\label{eq:triple}
 \En'(z)=\En(\widetilde z)+
 \sum_i\left(\frac{z_{C_i}^2}{xd_i}+
       \frac{(z_{U_i}-z_{V_i})^2}{(x+1)d_i}\right).
\end{equation}
In fact, writing the three potentials as
$m_i+t_i,m_i+h_i,m_i-h_i$, the Dirichlet form is
$m^\top Lm+\sum_i(xd_i t_i^2+(x+1)d_i h_i^2)$.
All mixed terms from the four equal cross edges cancel in the sum.
Separating variables in \eqref{eq:dual} gives \eqref{eq:triple}.
For $b'$ the aggregate is $b$ and the two outer demands agree.

To prove the last inequality in \eqref{eq:rec}, superimpose on any
perfect matching the auxiliary pairs $U_iV_i$, keeping parallel
pairs distinct. The result is a union of alternating even cycles
and odd-length paths pairing the centers. Choose signs on the
centers that are opposite on the induced pairs and have old energy
at least $J$. Extend alternately along paths and cycles. Then
$\widetilde z_i=z_{C_i}$ and $(z_{U_i}-z_{V_i})^2=4$ for every
$i$. Equation~\eqref{eq:triple} proves the claim.

Start with one unit edge with opposite demands, so
$D_0=2$ and $\En_0(b)=J_0=1$. Choose $x=2+\sqrt5$, the positive
solution of $p=1$. At depth $r$ we have
\[
  D_r=2,\qquad \En_r(b^{(r)})=1+2r/x,\qquad J_r\ge1+2r .
\]
By \eqref{eq:reverse}, $\CS^2\ge (1+2r)/(1+2r/x)$ for every $r$.
Letting $r\to\infty$ gives the asserted lower bound. The limits
are successive: for each fixed depth the network is finite, and
the approximation by rational conductances and then by simple
graphs can be made to any prescribed accuracy.

\section{A deterministic algorithm for a supplied coupling}
\label{sec:algorithm}

Given $Q$, we first apply Lemma~\ref{lem:weak} to its capacities
and then factor the cube tests on the resulting network. This
order allows us to round $Q$ without evaluating a cut norm.

\subsection{Computable weights for cube tests}

For the analysis we use Krivine's bound $K_G<1.79$
\cite{Krivine,Pisier}. Set $a=\log(1+\sqrt2)$, so $\sinh a=1$.
Given two families of unit vectors, replace each vector $u$ by the
direct sum of its odd tensor powers $u^{\otimes(2j+1)}$ weighted
by $\sqrt{a^{2j+1}/(2j+1)!}$, and on the second family multiply
the $j$th summand by $(-1)^j$. These are unit vectors with cross
inner products $\sin(a\langle u,v\rangle)$. On the finite-dimensional
span of the resulting families take the signs of the projections
onto a common standard Gaussian. By planar rotation symmetry the
expected sign product at angle $\theta$ is $1-2\theta/\pi$, here
$2a\langle u,v\rangle/\pi$. Averaging gives $K_G\le\pi/(2a)<1.79$.

\begin{lemma}\label{lem:sdp}
For a rational $m$ by $l$ matrix $R$ with $m,l\ge1$, positive
rational probabilities $p_i$ can be found in polynomial time such
that
\[
       \sum_i (Rt)_i^2/p_i\le16D(R)^2
                       \qquad(\|t\|_\infty\le1).
\]
\end{lemma}
\begin{proof}
For $R=0$ take uniform weights. Otherwise divide by the largest
absolute entry, so $1\le D=D(R)\le ml$; the lower bound follows
by testing a coordinate. Consider the rational feasibility problem
\begin{equation}\label{eq:sdp}
 \sum_i p_i=1,\quad p_i\ge1/(4m),\quad
 \sum_j y_j\le H,\quad
 \begin{pmatrix}\diag(p)&R\\R^\top&\diag(y)\end{pmatrix}\succeq0.
\end{equation}
Any feasible point gives the desired bound with $H$ in place
of $16D^2$ by the Schur complement.

By \eqref{eq:grothfactor} and Lemma~\ref{lem:factor} with $T$
ranging over all correlation matrices, we may mix the resulting
probabilities with a quarter uniform mass to get $p_i\ge 1/(4m)$
and
\[
 M=R^\top\diag(p)^{-1}R,\qquad
 \max_{T\succeq0,\ T_{jj}=1}\tr(MT)
                    \le\tfrac43 K_G^2D^2<4.28D^2.
\]
This maximum is the least $\sum_j y_j$ with $\diag(y)\succeq M$.
Indeed the optimal value as a function of the positive prescribed
diagonal is finite, concave and homogeneous. A supporting affine
upper bound at the all-ones vector is linear by homogeneity.
Its coefficient vector $y$ gives equality there and dominates the
objective for every positive semidefinite $T$ (add $\eta I$ and
pass to the limit for zero diagonal entries). Testing rank-one $T$
gives the required matrix inequality; the converse follows by trace
duality.

Try $H=(5/4)^j$ for $j=0,1,\ldots$. By the first $H\ge6D^2$
the feasible set contains a ball of inverse-polynomial radius in
the affine space $\sum p_i=1$. In fact, mix the preceding feasible
choice of cost below $4.28D^2$ with proportion
$\lambda=1/(100m^2l(l+1))$ of
\[
               p_i=1/m,\qquad y_j=4m^2l+2.
\]
The latter block matrix dominates $I/(2m)$ by the Schur complement
and $\|R\|_{\rm op}^2\le ml$. The mixed point has eigenvalue
margin at least $\lambda/(2m)$, probability margins at least
$3\lambda/(4m)$ and budget margin greater than one. Eliminating the
last $p_i$ gives, for example, an inner radius
$\lambda/(10m^2(l+1))$ in the remaining variables.

An outer radius is $1+H$, since $p,y$ are nonnegative with bounded
sums. In dimension $d=m+l-1$ let $\rho$ denote the inner radius
above. Use the central-cut algorithm in the proof of
\cite[Theorem~3.2.1]{GLS} with tolerance $(\rho/d)^d$ and an
exact separation oracle. The algorithm accepts a center only when
the oracle accepts it, hence returns a rational feasible point or
an enclosing ellipsoid of volume at most $(\rho/d)^d$. The latter
excludes a ball of radius $\rho$, which would contain a cube of
side $2\rho/d$. For $d=1$ we can simply take $p_1=1$.

For the oracle, in symmetric elimination a negative pivot
or a zero diagonal entry with a nonzero off-diagonal entry gives a
rational negative direction. Pulling it back gives a separating
linear inequality in \eqref{eq:sdp}. After eliminating the last
probability, a violated inequality with zero normal certifies
infeasibility; otherwise scale the separating vector
to have infinity norm one.
The Schur complement entries
are ratios of minors and the direction may be obtained by solving
a subsystem, so their encoding lengths are polynomial in the query
and input lengths. There are $O(1+\log(ml))$ trials. The first
success has $H\le7.5D^2$; undoing the normalization keeps the same
probabilities and proves the lemma.
\end{proof}

\subsection{Rounding and running time}

Use the lists $x,y$ in the proof of \eqref{eq:tel}, writing $X$
for the combined list on $2n$ vertices. Regard $Q$ as capacities
between the lists, carrying demand $+1$ on the first and $-1$ on
the second. Let $U$ be the capacities furnished by
Lemma~\ref{lem:weak}. Form the matrix $R$ with rows
$U_{ij}(X_i-X_j)^\top$ on its positive edges. By \eqref{eq:layer},
$D(R)=D_X(U)\le10D_X(Q)=10D_Q$. Use Lemma~\ref{lem:sdp} to give the edges
conductances $c_e=U_e^2/p_e$. Then $\sum U_e^2/c_e=1$, while
for every cube test the energy of its potential on the list is
at most $16D(R)^2$. Lemma~\ref{lem:strong} now gives a pairing,
hence a permutation $P$, with
\[
                D_P\le252\cdot4\cdot10 D_Q=10080D_Q.
\]
The first inequality in \eqref{eq:tel} therefore gives
$\Delta_P\le81000\Delta_Q$.

It remains to bound the bit complexity of the three rounding steps.

\emph{Weak cuts.} To find a nontrivial cut below a threshold,
try each choice of a vertex on each side and use a minimum cut.
To shrink the shore $C$ until minimal, try every ordered pair of
distinct vertices of $C$, keeping the first on the near side and
forcing the second and the entire exterior onto the far side.
This tests every possible strict shrinkage, since any nonempty
proper subset separates some such pair. Each success decreases $|C|$.
For each internal edge and each orientation minimize
$q(B)-g(B)$ subject to separating its ends in that order. This is
again a minimum cut: attach positive $g_i$ to the source and
negative $g_i$ to the sink, with capacities $|g_i|$, and subtract
$T$ from the cut value. Keep one witnessing tight set per
successful test. In forming the classes it suffices to use these
sets: the proof of \eqref{eq:class} works for any subfamily and
every protected edge is still separated. Subsequent splits are
ordinary minimum cuts.

Use rational maximum flows, for instance by shortest augmenting
paths \cite{EK}. From an initial common denominator for $Q$ we
need introduce at most a factor of five per removal: the reduced
capacities have this denominator and integral flows exist after
scaling. Bottleneck path subtraction and the addition of shortcut
capacities respect it. The total capacity in the remaining network
cannot increase, by the cut bound summed over singletons. There
are at most $2n$ removals and each path subtraction exhausts an
edge. Thus all intermediate capacities have polynomial bit length.

\emph{Spectral choices.} In Lemma~\ref{lem:barrier},
$H+J=\tfrac35 L+2\alpha U\preceq2L$, so $g\ge R_e/2$. The
positive rational $c_eR_e$ has polynomial bit length by the
determinant formula for inversion. Hence the dyadic multiplier
$1/p$ has polynomial bit length, uniformly over all prior choices.
Recompute the two slacks from the original summands and the
selected multipliers. Rational inversion and comparison of the
two possible new potential totals then use only polynomial bit
lengths. No eigenvector or square root is needed.

\emph{Flow rounding.} Solve the grounded linear systems for
the electrical flows over the rationals. The cycle adjustments
preserve a common denominator for the solution and fix at least
one additional edge per step. Cycle removal also takes at most
one step per edge, and only $n$ unit paths are needed. This
completes the proof of Theorem~\ref{thm:main}.

\section*{Statement on Contributions and AI Use}
\addcontentsline{toc}{section}{Statement on Contributions and AI Use}
We initiated and coordinated the research presented in this paper.
The mathematical discoveries, proofs, manuscript, and Lean formalization
were produced by GPT 6.3 Astra. We do not claim personal credit for
the mathematical discoveries or proofs.

\par\medskip\noindent\textbf{Formal verification.}\enspace
The comparison and lower bounds in Theorem~\ref{thm:main} and the
statements of Theorems~\ref{thm:pair} and~\ref{thm:constants} have
been formally verified in Lean. For rational input, the formalization
also establishes the discrepancy bound in Section~\ref{sec:algorithm}
for a separate exhaustive search procedure. The polynomial-time
algorithm presented in Section~\ref{sec:algorithm} and its
bit-complexity analysis have not been formalized.

The Lean certificate is available at
\mbox{\urlstyle{same}\url{https://github.com/Yazum/lean-cut-distance}}.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
Ruonan Li, Northwestern Polytechnical University
(\href{mailto:rnli@nwpu.edu.cn}{\texttt{rnli@nwpu.edu.cn}})\\[2pt]
Chuandong Xu, Xidian University
(\href{mailto:xuchuandong@xidian.edu.cn}{\texttt{xuchuandong@xidian.edu.cn}})
\end{minipage}
\end{document}